\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=29mm,top=26mm,bottom=29mm]{geometry}
\usepackage[hidelinks,pdfauthor={Ke Yu},pdftitle={Admissible tuples of diameter less than k log k}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\rho^*}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\pr}{\text{ prime}}

\newcommand{\lf}[1]{\lfloor #1\rfloor}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\begin{center}
{\LARGE Admissible tuples of diameter less than $k\log k$\par}
\medskip
{\large Ke Yu}\par
\smallskip
21 December 2026
\end{center}
\begin{abstract}
For every sufficiently large $k$, we construct an admissible $k$-tuple
of diameter less than $k\log k$. We save a proportion
$b\log_4 k/(\log_2 k\,\log_3 k)$ for any fixed $0<b<\log 2$, where
$\log_j$ denotes the $j$-fold iterated natural logarithm.
This proves an upper bound conjectured by Polymath and follows from
a density estimate that implies Conjecture~1 of Gordon and Rodemich.
The key step is to choose one residue class for each large prime
so that, for each quotient, all the deleted integers satisfy the
same family of quadratic residue conditions.
\end{abstract}

\section{Density and diameter}
A finite set of integers is \emph{admissible} if it misses at least
one residue class modulo every prime. Write $\R(x)$ for the largest
size of an admissible subset of $[1,x]$, $\pi(x)$ for the prime counting
function and $H(k)$ for the least diameter of an admissible set of
$k$ distinct integers. Translation and reflection preserve admissibility.
All logarithms are natural. At a sufficiently large real argument $x$ put
\[
 t=\log x,\quad L=\log t,\quad u=\log L,\quad v=\log u,\qquad
 X=\frac{x}{t},\quad g(x)=\frac{v}{Lu}.
\]
We also write $t(x),L(x),u(x),v(x),X(x)$ for these functions.

\begin{theorem}\label{main}
The maximal size of an admissible set satisfies
\[
 \liminf_{x\to\infty}\frac{\R(x)-\pi(x)}{X(x)g(x)}\ \ge\ \log 2.
\]
\end{theorem}

\begin{corollary}\label{diam}
For every fixed $0<b<\log 2$ and all sufficiently large
integers $k$ there is an admissible tuple $0=h_1<\cdots<h_k$ with
\[
 h_k=H(k)<k\log k\,(1-bg(k)),\qquad
 \frac1k\sum_{i=1}^k h_i<\frac{k\log k}{2}(1-bg(k)).
\]
\end{corollary}

Thus $H(k)<k\log k$ eventually. In particular this gives the upper
bound $\lfloor k\log k+k\rfloor$ conjectured for all sufficiently
large $k$ by Polymath \cite[\S10.2, after Table~4]{Poly}.
The assertion for every $k\ge389$ discussed in \cite[p.~7]{Suth}
requires control of a finite range that our asymptotic result does
not cover. We leave open whether $H(k)\sim k\log k$.
The Lean proof is archived at \href{https://doi.org/10.5281/zenodo.25472547}{doi:10.5281/zenodo.25472547}.

\newpage
\subsection*{Comparison with earlier bounds}
For a positive integer $N$, $\R(N)$ also equals the maximum number of integers
coprime to $\prod_{p\le N}p$ in a block of $N$ consecutive integers.
Indeed, these integers form an admissible set. Conversely, given a missed
class $a_p$ for each prime $p\le N$, translate the block by an integer
congruent to $-a_p$ modulo each $p$. Such a translation exists by the
Chinese remainder theorem. This equivalence does not require any
conjecture on prime tuples.

Hensley and Richards \cite{HR} obtained a lower bound
$(\log 2-o(1))x/t^2$ for $\R(x)-\pi(x)$. Gordon and Rodemich
\cite[\S2.4, Conjecture~1]{GR} proposed the lower bound
$(1+o(1))xu/t^2$. Using a construction of Schinzel, Konyagin
\cite{Kon} reported the coefficient $1/2$ on this last scale
(see also \cite[\S1.7, note~7]{Gra}).
By Theorem~\ref{main}, the excess divided by this scale tends to infinity, since
\[
 \frac{Xg(x)}{xu/t^2}=\frac{tv}{Lu^2}\longrightarrow\infty .
\]

\section{Overlapping the classes at large moduli}
For each large prime $p$ we discard one residue class. If we
add the costs separately we lose too much. We choose the classes so
that, for a fixed quotient $j$, the possible remainders force the
deleted integers into a small set independent of $p$.

\begin{lemma}\label{crt}
Let $1<M<Q<N$ be integers with $M$ odd and squarefree. For each
integer $p$ with $Q<p\le N$, let $0\le a_p<M$ represent $-p^2$
modulo $M$. Then the union
\[
 E=\bigcup_{Q<p\le N}\{n\in[1,N]\cap\mathbb Z:n\equiv a_p\pmod p\}
\]
has size at most
\[
  (\lf{N/Q}+1)(N/M+1)
       \prod_{\substack{r\mid M\\r\pr}}\frac{r+1}{2}.
\]
\end{lemma}
\begin{proof}
Since $a_p<p$, write $n=a_p+jp$ with $0\le j\le N/Q$.
Fix $j$. For every prime divisor $r$ of $M$ we have
\[
 j^2-4n\equiv(j-2p)^2\pmod r.
\]
As $n$ runs through the classes modulo $r$, the left side is a
bijection. The right side takes at most $(r+1)/2$ values, including
zero. By the Chinese remainder theorem at most
$\prod_{r\mid M,\ r\pr}\bigl((r+1)/2\bigr)$ classes modulo $M$ occur.
Each contributes at most $N/M+1$ integers. Summing over $j$ gives
the bound.
\end{proof}

\newpage
The square completion is related to the odd-characteristic Kakeya
construction of Mockenhaupt and Tao as presented by Saraf and Sudan
\cite[\S3, Theorem~7]{SS}. For a related problem about unions of
multiples of selected primes in an interval, see Green and Ruzsa
\cite[Proposition~4.1]{Green}. Lemma~\ref{crt} handles all moduli
above the cutoff simultaneously, with a separate cost for each quotient.

\subsection*{The size of the union}
Take $x=N$ integral. From now on $r$ in sums and products denotes
a prime. We use the prime number theorem in the form
\begin{equation}\label{pnt}
 \pi(z)=\frac{z}{\log z}+O\left(\frac{z}{\log^2 z}\right).
\end{equation}
Fix $0<c<\log 2$ and $c/\log 2<\eta<1$. Set
\[
 T=ct/L,\qquad Q=\lf{Ne^{-T}},\qquad
 M=\prod_{3\le r\le\eta t}r .
\]
There are $(\eta+o(1))t/L$ factors in $M$, and
$\log M\le\pi(\eta t)\log(\eta t)=(\eta+o(1))t$.
Thus $M<Q$ eventually. The product in Lemma~\ref{crt} equals
\[
 M\exp\left(-(\pi(\eta t)-1)\log 2+
             \sum_{r\mid M}\log(1+1/r)\right).
\]
The sum is $O(L)$ even if we sum over all integers from $2$ to $\eta t$.
Since $N/Q\sim e^T$ and $M<N$, we obtain
\begin{equation}\label{cost}
 |E|\le N\exp\bigl(-(\eta\log 2-c+o(1))t/L\bigr)=o(N/t^2).
\end{equation}
The factor $1/2$ saved at each auxiliary prime is the source of the
constant $\log 2$ in Theorem~\ref{main}.

\section{The count at small primes}
Let $2\le y<Q$ and $D\ge1$ be integers with $DQ\le N$. Write
$\mathcal D_y$ for the positive integers with no prime factor greater
than $y$, including~$1$. Start with the integers
\[
 n=dq\le N,\qquad d\in\mathcal D_y,\quad d\le D,\quad q>Q\text{ prime}.
\]
The representation is unique, since $q$ is the only prime factor above
$y$. For $y<r\le Q$ the class zero is already missing. Independently
for every $r\le y$ delete a uniformly chosen nonzero class modulo $r$.
A point $dq$ survives with probability
\[
 w(d)=\prod_{\substack{r\le y\\r\nmid d}}\left(1-\frac1{r-1}\right).
\]
Hence some choice leaves at least the expected number
\begin{equation}\label{count}
 S=\sum_{\substack{d\in\mathcal D_y\\d\le D}} w(d)
       \bigl(\pi(N/d)-\pi(Q)\bigr).
\end{equation}

\newpage
\section{The logarithmic moment after truncation}
The weights $w(d)/d$ on $\mathcal D_y$ sum to one. Indeed, choose the
exponents $\nu_r$ independently, with probabilities
\[
 \Prob(\nu_r=0)=1-\frac1{r-1},\qquad
 \Prob(\nu_r=j)=r^{-j}\quad(j\ge1).
\]
Then the product $\prod_{r\le y}r^{\nu_r}$ has this law. We now use $d$
for the random product. The point of the next estimate is that the
same tail bound controls both the mass and the logarithmic moment.

\begin{lemma}\label{tilt}
Let $y\ge2$, $D\ge1$ be integers, $0<s\le1/2$, $\lambda\ge s\log y$,
and $B\ge0$. If
\begin{equation}\label{slack}
 B+16\lambda e^\lambda\le s(\log D-\log y),
\end{equation}
then
\[
 \Prob(d\le D)\ge1-e^{-B},\qquad
 \E[(\log d)\ind_{\{d\le D\}}]\ge(1-e^{-B})(\log y-1).
\]
\end{lemma}
\begin{proof}
For $r\le y$ put $F_r=\E r^{s\nu_r}$. Summing a geometric series gives
\[
 F_r=\frac1{1-r^{s-1}}-\frac1{r-1},\qquad
 F_r-1=\frac{r^s-1}{(r-1)(1-r^{s-1})}
       \le 8se^\lambda\frac{\log r}{r}.
\]
Here $1-r^{s-1}\ge1-1/\sqrt2>1/4$ and $e^h-1\le he^h$ for $h\ge0$.
Since $\lf{y/r}\ge y/(2r)$ for $r\le y$, the factorial identity gives
\[
 \frac y2\sum_{r\le y}\frac{\log r}{r}
 \le\log(y!)=\sum_{r^j\le y,\,j\ge1}\lf{y/r^j}\log r\le y\log y .
\]
By independence and $\log F_r\le F_r-1$,
\begin{equation}\label{exp}
 \log \E d^s=\sum_{r\le y}\log F_r
 \le16se^\lambda\log y\le16\lambda e^\lambda.
\end{equation}
By \eqref{slack}, $(D/y)^{-s}\E d^s\le e^{-B}$.
Markov's inequality gives the first claim.

For each $r\le y$, the probability that $r\mid d$ is $1/(r-1)$.
Conditionally on this event, the local factor in the moment of $d/r$ is
\[
 \E[r^{s(\nu_r-1)}\mid\nu_r\ge1]=
 \frac{1-1/r}{1-r^{s-1}}\le F_r,
\]
since the difference between $F_r$ and this factor equals
$(r^s-1)/(r(r-1)(1-r^{s-1}))\ge0$. All other factors are unchanged. Thus
$\Prob(d>D\mid r\mid d)\le(D/r)^{-s}\E d^s\le e^{-B}$.
Using $\log d\ge\sum_{r\mid d}\log r$ now gives
\[
 \E[(\log d)\ind_{\{d\le D\}}]\ge
 (1-e^{-B})\sum_{r\le y}\frac{\log r}{r-1}
 \ge(1-e^{-B})\frac{\log(y!)}{y}.
\]
The second inequality follows by dropping the floors in the factorial
identity. Integrating $\log z$ from $1$ to $y$ finishes the proof.
\end{proof}

\newpage
\section{Proof of Theorem~\ref{main}}
We arrange for the loss from the truncation $d\le D$ to be smaller
than the gain from the logarithmic moment. All constants in what
follows are fixed before $N$ tends to infinity.

\subsection*{Choosing the two cutoffs}
Fix $0<a<\beta<c<\log 2$, and use $N,t,L,u,v,X,T,Q$ as in
Section~2. Fix $c/\log 2<\eta<1$ and form $M,E$ as there. Set
\[
 Y=atg(N),\qquad Z=\beta t/L,\qquad
 y=\lf{e^Y},\quad D=\lf{e^Z}.
\]
Since $Y/Z=(a/\beta)v/u\to0$ and $Z=o(t)$, eventually
$2\le y<D<Q$ and $\log(N/D)\ge t/2$. Moreover
\begin{equation}\label{cost2}
 DQ\le N\exp\bigl(-(c-\beta)t/L\bigr)=o(N/t^2).
\end{equation}
Take $a/\beta<\omega<1$, $1<A<\omega\beta/a$, and put
\[
 s=\frac{\omega}{a}\,\frac{Lu}{t},\qquad \lambda=\omega v,\qquad B=Au .
\]
Then $0<s\le1/2$ eventually, $s\log y\le sY=\lambda$ and
\[
 s(\log D-\log y)
 \ge \frac{\omega\beta}{a}u-s\log 2-\lambda .
\]
Here $\log D\ge Z-\log 2$. Since $\lambda e^\lambda=\omega v u^\omega=o(u)$,
condition~\eqref{slack} holds for all large $N$. Thus the omitted
mass is at most
\[
 \delta=e^{-Au}=L^{-A}=o(g(N)),
 \qquad
 \frac{\delta}{g(N)}=\frac{u}{v}e^{-(A-1)u}\longrightarrow0 .
\]

\subsection*{Putting the estimates together}
For each $d\le D$, \eqref{pnt} and $\log(N/d)\ge t/2$ give, with
one absolute constant $C>0$,
\[
 \pi(N/d)\ge\frac{X}{d}\left(1+\frac{\log d}{t}-\frac{C}{t}\right),
\]
using $(1-z)^{-1}\ge1+z$ for $0\le z<1$.
The subtraction in \eqref{count} costs at most $DQ$.
Applying Lemma~\ref{tilt} and $\log y\ge Y-\log 2$, we get
\[
 \begin{aligned}
 S&\ge X(1-\delta)\left(1-\frac{C}{t}+\frac{\log y-1}{t}\right)-DQ\\
  &\ge X\bigl(1+ag(N)-o(g(N))\bigr).
 \end{aligned}
\]
In the last line we used \eqref{cost2} and $1/t=o(g(N))$.
Choose a realization with at least $S$ survivors and remove $E$.
The remaining set misses a class at every prime up to $N$. A larger
prime has more classes than there are points. By \eqref{cost},
$\R(N)\ge\pi(N)+(a-o(1))Xg(N)$.
For $N=\lf{x}$ the two counts are unchanged and $X(x)g(x)\sim X(N)g(N)$.
Taking the lower limit and then letting $a$ increase to $\log 2$
proves Theorem~\ref{main}. \hfill$\square$

\newpage
\section{Consequences}

\begin{proof}[Proof of Corollary~\ref{diam}]
Fix $b<d<a<\log 2$ with $b>0$. Write $K=\log k$, $G=g(k)$ and
\[
 x=k K(1-dG).
\]
Here $G\to0$ and $\log K/K=o(G)$. It follows that
\[
 \log x=K+\log K+O(G),\quad g(x)\sim G,\quad
 \frac{x}{\log x}=k\bigl(1-dG+o(G)\bigr).
\]
The middle assertion follows by taking successive logarithms
of $\log x\sim K$. By Theorem~\ref{main} and \eqref{pnt},
\[
 \R(x)\ge\pi(x)+aX(x)g(x)
       =k\bigl(1+(a-d)G+o(G)\bigr)>k
\]
for all large $k$. Taking $k$ of the points gives
$H(k)\le\lf{x}-1< kK(1-bG)$. \label{reflection}Translate a tuple of minimum diameter
to start at zero and reflect it by $h\mapsto H(k)-h$. The two
means sum to $H(k)$. Choose an orientation with mean at most $H(k)/2$.
\end{proof}

The saving in Theorem~\ref{main} also changes the convergence of a
natural weighted sum. A lower bound of order $xu/t^2$ alone would
give a convergent comparison series. Here even the signed excess
has a divergent sum.

\begin{corollary}\label{sum}
As $R$ tends to infinity through the positive integers,
\[
 \liminf_{R\to\infty}\frac1{v(R)^2}
 \sum_{n=1}^{R}\frac{\R(n)-\pi(n)}{n(n+1)}
 \ \ge\ \frac{\log 2}{2}.
\]
Consequently $\int_1^x(\R(z)-\pi(z))\,dz/z^2$ tends to $+\infty$.
\end{corollary}
\begin{proof}
Fix $0<c<b<\log 2$. For large $n$ we have
\[
 0<v(n+1)-v(n)\le\frac1{n\,t(n)L(n)u(n)}
\]
by the mean value theorem. Since $v(n)\to\infty$ and
$v(n+1)/v(n)\to1$, for all sufficiently large $n$,
\[
 \frac c2\bigl(v(n+1)^2-v(n)^2\bigr)
 \le b\,\frac{X(n)g(n)}{n(n+1)}
 \le \frac{\R(n)-\pi(n)}{n(n+1)} .
\]
The last inequality is Theorem~\ref{main}. Summing gives the result
after division by $v(R)^2$ and passage to $c\uparrow\log 2$.
For the integral, both counts are constant on $[n,n+1)$ and
$\int_n^{n+1}z^{-2}\,dz=1/(n(n+1))$. The integrand is eventually
nonnegative.
\end{proof}

\newpage
\section*{Formal verification}
The companion Lean~4 project proves Theorem~\ref{main} with real
endpoints, and proves that the ratio on the Gordon--Rodemich scale
tends to $+\infty$. The formal proof of Corollary~\ref{diam}
includes minimization over intervals, attainment of both endpoints
and the choice of orientation. The two strict bounds are also checked
for a single witness. For Corollary~\ref{sum} the project verifies
both the signed lower limit and the divergence of the integral
through arbitrary real endpoints.

In the formal proof, finite recursion on primes replaces the infinite
law in Section~4. The estimate \eqref{pnt} follows from
\texttt{MediumPNT} in \cite{PNT}. The file \texttt{VerifyStatements.lean}
restates eleven results without project-specific
definitions. All eleven were checked locally against these statements
through the Lean kernel using
\href{https://github.com/Goldbach-Proofs/leck/releases/tag/v0.5.6}{Leck~0.5.6}.
The reported axioms are \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

\subsection*{Acknowledgements and disclosure}
We thank the contributors to Lean, Mathlib, LeanArchitect, Leck and
the Prime Number Theorem and More project. AI systems developed the mathematical arguments, formalized the results, drafted the paper and performed internal checks. This manuscript has not undergone external
peer review.

\end{document}